\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{microtype}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{problem}[theorem]{Problem}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Disk}{\mathbb{D}}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\arsinh}{\operatorname{arsinh}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dm}{\,dm}

\title{Bounded convex domains in $\mathbb{C}^2$ whose Bergman kernels have interior zeros}

\author{Toru Tanaka\\
\small ORCID: \href{https://orcid.org/0009-0000-1892-9641}{\nolinkurl{0009-0000-1892-9641}}}

\date{December 2026}

\begin{document}

\maketitle

\begin{abstract}
We exhibit explicit bounded convex domains in $\C^2$ whose Bergman kernels vanish at pairs of interior points, answering Problem~5 of H.~P.~Boas's survey on Lu Qi-Keng's problem (2000).
For $0<e<1$ let
\[
D_e=\bigl\{(z,w)\in\C^2:\ |z|+|w|<1,\ \ (1-e)|\Im z|+|w|<1-\tfrac34 e\bigr\},
\]
the intersection of the domain $\{|z|+|w|<1\}$ of Boas, Fu and Straube with a second convex region.
We prove that for every $0<e\le 2^{-256}$ the Bergman kernel satisfies $K_{D_e}((x_e,0),(-x_e,0))<0$ at $x_e=1-e^2$.
Since the kernel is real at pairs of real points and positive on the diagonal, it vanishes at $((x,0),(-x,0))$ for some $0<x<x_e$.
A second, independent proof, based on Cartesian slices and a residue, certifies in exact rational arithmetic that at $e=10^{-6}$ and $e=2^{-256}$ one has $K_{D_e}((x,0),(-x,0))<0$ for all $x<1$ sufficiently close to $1$ (giving an interior zero on $(0,1)$), and certifies the opposite sign in the same boundary limit when the cutoff $3/4$ is replaced by $1/4$.
The first proof reduces the kernel on $\{w=0\}$ to a weighted Bergman kernel of the unit disk and shows that the perturbation of the weight changes the kernel at the nearly antipodal pair by an amount of exact order $e^{3/2}$:
\[
\lim_{e\to 0^+} 2\pi^2 e^{-3/2} K_{D_e}\bigl((x_e,0),(-x_e,0)\bigr)=\frac{384\sqrt2}{\pi}\,I\bigl(\tfrac34\bigr)=-\frac{722094183}{781250000},
\]
where $I(a)=\int_0^a\sqrt{r(a-r)}\,(a-r)(1-r)\,\Re\bigl[(1-ir)^2(1+ir)^{-8}\bigr]\,dr$.
The closed form $I(3/4)=-240698061\pi/(10^{11}\sqrt2)$ comes from an elementary semicircle integral.
For every $e\in(0,2^{-256}]\cup\{10^{-6}\}$, smoothing the two defining functions yields bounded strongly convex domains with real-analytic boundary that exhaust $D_e$; by Ramadanov's theorem their Bergman kernels also have interior zeros for all sufficiently small smoothing parameters.
The first proof is self-contained and pen-and-paper, the second uses exact rational enclosures in standard-library Python, and a companion standard-library Python script independently encloses the sign of $I(3/4)$ by interval arithmetic.
Theorem~1.2(a) and Theorem~1.3 for $0<e\le 2^{-256}$ are also formally verified from first principles in Lean~4 with Mathlib (Palomar Registry \texttt{PALOMAR-2026-12-05-000038}).
\end{abstract}


\section{Introduction}
\label{sec:intro}

Let $\Omega\subset\C^n$ be a bounded domain and let $A^2(\Omega)$ be the Hilbert space of holomorphic functions $F$ on $\Omega$ with $\int_\Omega|F|^2\,dV<\infty$, where $dV$ is Lebesgue measure.
Point evaluations are bounded on $A^2(\Omega)$, so there is a unique function $K_\Omega$ on $\Omega\times\Omega$, the \emph{Bergman kernel}, such that $K_\Omega(\cdot,\eta)\in A^2(\Omega)$ and $F(\eta)=\int_\Omega F\,\overline{K_\Omega(\cdot,\eta)}\,dV$ for all $F\in A^2(\Omega)$ and $\eta\in\Omega$; see~\cite{krantz2001}.
In 1966 Lu Qi-Keng~\cite{lu1966} asked whether the Bergman kernel of a domain is zero-free; zeros obstruct the global definition of Bergman representative coordinates.
Skwarczy\'nski~\cite{skwarczynski1969} called the affirmative answer the Lu Qi-Keng conjecture, and a domain whose kernel has no zeros in $\Omega\times\Omega$ is called a \emph{Lu Qi-Keng domain}.
We refer to Boas's survey~\cite{boas2000} for the history.

In the plane, bounded simply connected domains are Lu Qi-Keng domains by the Riemann mapping theorem~\cite[Section~4]{boas2000}, while annuli are not~\cite{skwarczynski1969,rosenthal1969}; see~\cite{suitayamada1976} for multiply connected domains.
In higher dimensions Boas~\cite{boas1986} constructed a smooth bounded strongly pseudoconvex domain in $\C^2$, with closure diffeomorphic to the closed ball, whose kernel has zeros, and later showed that the bounded Lu Qi-Keng domains of holomorphy are nowhere dense in a natural topology~\cite{boas1996}.

\emph{Convex domains.}
Boas, Fu and Straube~\cite{boasfustraube1999} proved that the convex domain $\{|z_1|+|z_2|+|z_3|<1\}\subset\C^3$ is not a Lu Qi-Keng domain; consequently there are bounded convex, and even smoothly bounded strongly convex, domains with kernel zeros in every dimension $n\ge 3$~\cite[p.~264]{boas2000}.
In $\C^2$ the analogous domain
\[
D_0=\{(z,w)\in\C^2:\ |z|+|w|<1\}
\]
behaves differently: its kernel has no zeros in the interior, while its explicit extension to the boundary vanishes at the boundary pair $(1,0)$, $(-1,0)$ (in particular $K_{D_0}((x,0),(-x,0))\to 0$ as $x\to 1^-$)~\cite[Section~3]{boasfustraube1999}.
Boas, Fu and Straube remarked that ``it would be interesting to find a bounded convex domain in dimension $n=2$ whose Bergman kernel function has zeroes''~\cite[Remarks]{boasfustraube1999}, and Boas posed the question as follows.

\begin{problem}[{Boas~\cite[p.~265]{boas2000}}]
\label{prob:boas}
Exhibit a bounded convex domain in $\C^2$ whose Bergman kernel function has zeroes in the interior of the domain.
\end{problem}

Chen~\cite[p.~122]{chen2006} constructed a bounded, smooth, algebraic, strictly pseudoconvex complete Reinhardt domain in $\C^2$ whose kernel has zeros and asked: ``Is the Lu Qi-Keng conjecture valid for convex domains in $\C^2$?''
Zhang and Yin~\cite[Section~4]{zhangyin2009} recorded that the question was still open and listed domains in $\C^2$ known to be Lu Qi-Keng domains, among them the ball, the bidisc, the minimal ball and the Thullen domains $\{|w|^{2p}+|z|^2<1\}$.
Engli\v{s}~\cite{englis2000} showed that, for suitable strongly convex bases and defining functions, Hartogs domains with sufficiently large fiber dimension are strongly convex and have kernel zeros; because the fiber dimension is unspecified and large, this does not yield examples in $\C^2$.
Recent work on zeros in $\C^2$ concerns non-convex Hartogs-type domains~\cite{edholmmathew2026,dengfu2026,fu2026}.

\subsection*{Main results}

For $0<a<1$ and $0<e<1$ put
\begin{equation}
\label{eq:domain}
D_{a,e}=\bigl\{(z,w)\in\C^2:\ |z|+|w|<1,\ \ (1-e)|\Im z|+|w|<1-ae\bigr\},
\qquad D_e=D_{3/4,e}.
\end{equation}

\begin{theorem}
\label{thm:main}
Each $D_e$ with $0<e<1$ is a bounded convex domain in $\C^2$ that contains the segment $(-1,1)\times\{0\}$.
\begin{enumerate}
\item[(a)] If $0<e\le 2^{-256}$ and $x_e=1-e^2$, then $K_{D_e}((x_e,0),(-x_e,0))<0$, and there is $0<x<x_e$ with
\[
K_{D_e}\bigl((x,0),(-x,0)\bigr)=0 .
\]
\item[(b)] If $e=10^{-6}$ or $e=2^{-256}$, then $K_{D_e}((x,0),(-x,0))<0$ for all $x<1$ sufficiently close to $1$, and there is $0<x<1$ with $K_{D_e}((x,0),(-x,0))=0$.
\end{enumerate}
In particular, each of these domains answers Problem~\ref{prob:boas}.
\end{theorem}

Part~(a) is proved twice in its main step: by a closed-form evaluation (Section~\ref{sec:proof-polar}) and, without the closed form, by a rigorous interval enclosure of the same integral (Section~\ref{sec:interval}).
Part~(b) has a separate proof in Cartesian coordinates (Section~\ref{sec:proof-cartesian}).
The value of $x$ is not determined; we have not computed it.

Smoothing the two defining functions gives strongly convex examples with real-analytic boundary.
For $t>0$, with $R=|z|^2+|w|^2$, put
\begin{gather*}
u_t=\sqrt{|z|^2+t^2}+\sqrt{|w|^2+t^2},\qquad
v_t=ae+(1-e)\sqrt{(\Im z)^2+t^2}+\sqrt{|w|^2+t^2},\\
\rho_t=tR+\tfrac12\Bigl(u_t+v_t+\sqrt{(u_t-v_t)^2+t^2}\Bigr),\qquad
D_{e,t}=\{\rho_t<1\}.
\end{gather*}

\begin{theorem}
\label{thm:smooth}
Let $a=3/4$ and let $e\in(0,2^{-256}]\cup\{10^{-6}\}$.
\begin{enumerate}
\item[(i)] $\rho_t$ is real analytic on $\C^2=\R^4$, its real Hessian satisfies $\nabla^2\rho_t\ge 2t\,I_4$, and $\rho_t(\bar z,\bar w)=\rho_t(z,w)$.
\item[(ii)] As $t$ decreases to $0$, $\rho_t$ decreases pointwise to $\rho_0=\max\{|z|+|w|,\ ae+(1-e)|\Im z|+|w|\}$, and $\rho_0\le\rho_t\le\rho_0+t(R+5/2)$.
\item[(iii)] For $0<t<(1-ae)/3$, $D_{e,t}$ is a bounded strongly convex domain with real-analytic boundary; $D_{e,t}\subset D_{e,t'}$ for $t'<t$, and $\bigcup_{t>0}D_{e,t}=D_e$.
\item[(iv)] There is $t_1>0$ such that for every $0<t<t_1$ there is $0<x<1$ with $(\pm x,0)\in D_{e,t}$ and $K_{D_{e,t}}((x,0),(-x,0))=0$.
\end{enumerate}
\end{theorem}

Strongly convex domains are strongly pseudoconvex, so Theorem~\ref{thm:smooth} also gives strongly pseudoconvex domains in $\C^2$ with real-analytic boundary that are convex and have kernel zeros.

\subsection*{The mechanism}

The domain $D_{a,e}$ is a Hartogs domain over the unit disk $\Disk$ with fibers $\{|w|<f_e(z)\}$.
On the slice $\{w=0\}$ its kernel is a weighted Bergman kernel of $\Disk$ (Lemma~\ref{lem:hartogs}).
For $e=0$ the weight is $(1-|z|)^2$, and
\[
K_{D_0}\bigl((x,0),(-x,0)\bigr)=\frac{6(1-x^2)}{\pi^2(1+x^2)^4},
\]
which is positive for $|x|<1$ and tends to $0$ as $x\to 1^-$, reflecting the boundary zero at $(1,0)$, $(-1,0)$ found in~\cite{boasfustraube1999}.
The second inequality in~\eqref{eq:domain} lowers the fiber radius by $O(e)$ only on a thin lens of width of order $\sqrt e$ around the segment $[-ia,ia]$, away from the points $\pm1$.
At the pair $\pm x_e$, $x_e=1-e^2$, the unperturbed value is of order $e^2$, while the first variation is of exact order $e^{3/2}$ with a coefficient proportional to $I(a)$; $I(3/4)<0<I(1/4)$.

\subsection*{Organization}

Section~\ref{sec:prelim} collects facts on Bergman kernels of Hartogs domains over the disk and a perturbation formula.
Section~\ref{sec:domains} describes $D_{a,e}$.
Section~\ref{sec:proof-polar} gives the first proof of Theorem~\ref{thm:main}(a) (polar coordinates and a closed form), and Section~\ref{sec:interval} gives the interval enclosure.
Section~\ref{sec:proof-cartesian} gives the second proof (Cartesian slices and a residue), which yields Theorem~\ref{thm:main}(b).
Section~\ref{sec:smooth} proves Theorem~\ref{thm:smooth}.
Section~\ref{sec:remarks} contains remarks and open questions, Section~\ref{sec:repro} describes the computer checks, Section~\ref{sec:prior} the search for prior work, and Section~\ref{sec:ai} the use of AI tools.

\section{Bergman kernels of Hartogs domains over the disk}
\label{sec:prelim}

Throughout, $\Disk=\{|z|<1\}$, $dA$ is area measure on $\C$, and $dm=dA/(2\pi)$, so that $m(\Disk)=1/2$.

\begin{lemma}
\label{lem:basic}
Let $\Omega\subset\C^n$ be a bounded domain.
\begin{enumerate}
\item[(a)] $K_\Omega(\zeta,\eta)=\overline{K_\Omega(\eta,\zeta)}$; $K_\Omega$ is holomorphic in $\zeta$, antiholomorphic in $\eta$, and continuous on $\Omega\times\Omega$; and $K_\Omega(\eta,\eta)>0$ for every $\eta\in\Omega$.
\item[(b)] If $\Omega$ is invariant under $\zeta\mapsto\bar\zeta$, then $K_\Omega(\bar\zeta,\bar\eta)=\overline{K_\Omega(\zeta,\eta)}$. In particular $K_\Omega(\zeta,\eta)\in\R$ when $\zeta,\eta\in\Omega\cap\R^n$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) These are standard~\cite{krantz2001}: $K_\Omega(\zeta,\eta)=\sum_j\varphi_j(\zeta)\overline{\varphi_j(\eta)}$ for any orthonormal basis $(\varphi_j)$ of $A^2(\Omega)$, with locally uniform convergence, and $K_\Omega(\eta,\eta)=\sup\{|F(\eta)|^2:\|F\|\le1\}\ge 1/\mathrm{vol}(\Omega)>0$ because constants belong to $A^2(\Omega)$.
(b) The map $F\mapsto F^\ast$, $F^\ast(\zeta)=\overline{F(\bar\zeta)}$, is a conjugate-linear isometric involution of $A^2(\Omega)$, so $\langle F^\ast,G^\ast\rangle=\overline{\langle F,G\rangle}$.
With $K_\eta=K_\Omega(\cdot,\eta)$ we get, for every $F$,
$F(\bar\eta)=\overline{F^\ast(\eta)}=\overline{\langle F^\ast,K_\eta\rangle}=\langle F,K_\eta^\ast\rangle$.
Hence $K_{\bar\eta}=K_\eta^\ast$, that is, $K_\Omega(\zeta,\bar\eta)=\overline{K_\Omega(\bar\zeta,\eta)}$ for all $\zeta,\eta$; replace $\zeta$ by $\bar\zeta$.
\end{proof}

For a continuous bounded function $\varphi:\Disk\to(0,\infty)$ let
\[
\Omega_\varphi=\{(z,w)\in\C^2:\ z\in\Disk,\ |w|<\varphi(z)\},
\]
a bounded domain, and let $H_\varphi$ be the space of holomorphic functions $g$ on $\Disk$ with $\|g\|_\varphi^2=\int_\Disk|g|^2\varphi^2\dm<\infty$.

\begin{lemma}
\label{lem:hartogs}
$H_\varphi$ is a Hilbert space with bounded point evaluations.
If $k_\varphi$ denotes its reproducing kernel, then for $p,q\in\Disk$
\[
K_{\Omega_\varphi}\bigl((p,0),(q,0)\bigr)=\frac{k_\varphi(p,q)}{2\pi^2}.
\]
\end{lemma}

\begin{proof}
Let $F\in A^2(\Omega_\varphi)$.
By Tonelli's theorem, $\int_{|w|<\varphi(z)}|F(z,w)|^2\,dA(w)<\infty$ for almost every $z\in\Disk$.
For any such $z$, $w\mapsto F(z,w)$ is holomorphic on $\{|w|<\varphi(z)\}$ and square integrable (hence integrable) there.
On each smaller disk $\{|w|<r\}$ ($0<r<\varphi(z)$) the mean value property and Cauchy--Schwarz give
\[
\int_{|w|<r}F(z,w)\,dA(w)=\pi r^2F(z,0),\qquad
\pi r^2|F(z,0)|^2\le\int_{|w|<r}|F(z,w)|^2\,dA(w),
\]
and letting $r\uparrow\varphi(z)$ by dominated and monotone convergence yields
\[
\int_{|w|<\varphi(z)}F(z,w)\,dA(w)=\pi\varphi(z)^2F(z,0),\qquad
\pi\varphi(z)^2|F(z,0)|^2\le\int_{|w|<\varphi(z)}|F(z,w)|^2\,dA(w).
\]
Put $(PF)(z,w)=F(z,0)$.
By Fubini's theorem $\|PF\|^2=\int_\Disk|F(z,0)|^2\pi\varphi^2\,dA\le\|F\|^2$, so $P$ is a bounded operator on $A^2(\Omega_\varphi)$ with $P^2=P$, and
\[
\langle PF,G\rangle=\int_\Disk F(z,0)\,\overline{G(z,0)}\,\pi\varphi(z)^2\,dA(z)=\langle F,PG\rangle
\]
for all $F,G\in A^2(\Omega_\varphi)$.
Hence $P$ is the orthogonal projection onto the closed subspace of functions independent of $w$, and $g\mapsto g(z)$ is a unitary map from $A^2(\Disk,\pi\varphi^2dA)$ onto that subspace; this gives the first assertion.
For $q\in\Disk$ let $K_q=K_{\Omega_\varphi}(\cdot,(q,0))$.
For every $F$, $F(q,0)=(PF)(q,0)=\langle PF,K_q\rangle=\langle F,PK_q\rangle$, so $PK_q=K_q$ and $K_q$ does not depend on $w$.
For $g\in A^2(\Disk,\pi\varphi^2dA)$ we then have $g(q)=\int_\Disk g\,\overline{K_q(\cdot,0)}\,\pi\varphi^2dA$, so $K_q(p,0)$ is the reproducing kernel of $A^2(\Disk,\pi\varphi^2dA)$ at $(p,q)$.
Since $\pi\varphi^2\,dA=2\pi^2\varphi^2\dm$, this kernel equals $k_\varphi(p,q)/(2\pi^2)$.
\end{proof}

\begin{lemma}
\label{lem:radial}
Let $f(z)=1-|z|$.
The reproducing kernel of $H_f$ is $k(p,q)=G(p\bar q)$, where
\[
G(v)=\frac{12(1+v)}{(1-v)^4}=\sum_{n\ge0}2(n+1)(n+2)(2n+3)\,v^n,
\qquad
G'(v)=\frac{12(5+3v)}{(1-v)^5}.
\]
For $|v|\le\rho<1$ one has $|G(v)|\le G(\rho)$ and $|G'(v)|\le G'(\rho)$; in particular $G(3/4)=5376<2^{13}$ and $G'(3/4)=89088<2^{17}$.
Moreover $\int_\Disk f^2\dm=1/12$.
\end{lemma}

\begin{proof}
For a holomorphic $g=\sum c_nz^n$ on $\Disk$, Parseval's identity on circles and monotone convergence give $\|g\|_f^2=\sum_n|c_n|^2\|z^n\|_f^2$ with
\[
\|z^n\|_f^2=\int_0^1r^{2n+1}(1-r)^2\,dr=\frac{2}{(2n+2)(2n+3)(2n+4)}.
\]
So $(z^n/\|z^n\|_f)_{n\ge0}$ is an orthonormal basis of $H_f$, and $k(p,q)=\sum_n(p\bar q)^n/\|z^n\|_f^2$.
Now $1/\|z^n\|_f^2=2(n+1)(n+2)(2n+3)$, and the coefficient of $v^n$ in $(1+v)/(1-v)^4$ is $\binom{n+3}{3}+\binom{n+2}{3}=(n+1)(n+2)(2n+3)/6$.
The bounds follow from the positivity of the Taylor coefficients of $G$ and $G'$; the last identity is $\int_0^1(1-r)^2r\,dr=1/12$.
\end{proof}

By Lemmas~\ref{lem:hartogs} and~\ref{lem:radial}, $K_{D_0}((x,0),(-x,0))=G(-x^2)/(2\pi^2)=6(1-x^2)/(\pi^2(1+x^2)^4)$ for $-1<x<1$.

The following perturbation formula is used in both proofs.
Let $\lambda$ be a positive constant multiple of $dA$, and let $\varphi_0,\varphi_1:\Disk\to(0,\infty)$ be continuous and bounded with $c\,\varphi_0\le\varphi_1\le\varphi_0$ for some $c\in(0,1]$.
Let $\mathcal H_i$ be the space of holomorphic $g$ on $\Disk$ with $\int|g|^2\varphi_i^2\,d\lambda<\infty$, with inner product $\langle\cdot,\cdot\rangle_i$ and reproducing kernel $k_i$, and write $k_{i,q}=k_i(\cdot,q)$.
Put
\[
\nu=(\varphi_0^2-\varphi_1^2)\,\lambda\ \ge0 .
\]

\begin{lemma}
\label{lem:perturb}
Let $\theta$ be either $1-c^2$ or $\int_\Disk k_0(z,z)\,d\nu(z)$, and assume $\theta<1$.
Then for $p,q\in\Disk$
\[
k_1(p,q)=k_0(p,q)+\int_\Disk k_0(z,q)\,k_0(p,z)\,d\nu(z)+\mathcal R(p,q),
\qquad
|\mathcal R(p,q)|\le\frac{\theta}{1-\theta}\,\|k_{0,p}\|_{L^2(\nu)}\,\|k_{0,q}\|_{L^2(\nu)} .
\]
\end{lemma}

\begin{proof}
Since $c^2\|g\|_0^2\le\|g\|_1^2\le\|g\|_0^2$, the spaces $\mathcal H_0$ and $\mathcal H_1$ coincide as sets.
Let $J:\mathcal H_0\to L^2(\nu)$ be the inclusion and $T=J^\ast J$, so that $\langle Tg,h\rangle_0=\int g\bar h\,d\nu$ and $\langle g,h\rangle_1=\langle(I-T)g,h\rangle_0$.
We have $\|T\|=\|J\|^2\le\theta$: indeed $\|Jg\|^2=\int|g|^2(\varphi_0^2-\varphi_1^2)\,d\lambda\le(1-c^2)\|g\|_0^2$, and $|g(z)|^2\le k_0(z,z)\|g\|_0^2$ gives $\|Jg\|^2\le\|g\|_0^2\int k_0(z,z)\,d\nu$.
Hence $I-T$ is invertible with $\|(I-T)^{-1}\|\le1/(1-\theta)$.
For $g\in\mathcal H_1$, $g(q)=\langle g,k_{0,q}\rangle_0=\langle(I-T)g,(I-T)^{-1}k_{0,q}\rangle_0=\langle g,(I-T)^{-1}k_{0,q}\rangle_1$, so $k_1(\cdot,q)=(I-T)^{-1}k_{0,q}$ and
\[
k_1(p,q)=\langle(I-T)^{-1}k_{0,q},k_{0,p}\rangle_0 .
\]
Insert $(I-T)^{-1}=I+T+T(I-T)^{-1}T$.
The first two terms give $k_0(p,q)$ and $\langle Tk_{0,q},k_{0,p}\rangle_0=\int k_0(z,q)\overline{k_0(z,p)}\,d\nu=\int k_0(z,q)k_0(p,z)\,d\nu$.
The remainder is $\mathcal R(p,q)=\langle(I-T)^{-1}Tk_{0,q},Tk_{0,p}\rangle_0$, and $\|Tk_{0,q}\|_0=\|J^\ast Jk_{0,q}\|_0\le\sqrt\theta\,\|k_{0,q}\|_{L^2(\nu)}$.
\end{proof}

\section{The domains}
\label{sec:domains}

Fix $0<a<1$ and $0<e<1$, and write $f(z)=1-|z|$,
\[
h(z)=\bigl[ae+(1-e)|\Im z|-|z|\bigr]_+,\qquad f_e=f-h,
\]
where $[s]_+=\max\{s,0\}$.

\begin{lemma}
\label{lem:domain}
\begin{enumerate}
\item[(a)] $D_{a,e}$ is a bounded convex domain, invariant under $(z,w)\mapsto(\bar z,\bar w)$, with $(-1,1)\times\{0\}\subset D_{a,e}\subset D_0$.
\item[(b)] $0\le h(z)\le e(a-|z|)_+\le ae\,f(z)$ on $\Disk$, so $(1-ae)f\le f_e\le f$ and $h=0$ on $\{|z|\ge a\}$; moreover $h(\bar z)=h(-z)=h(z)$.
\item[(c)] $D_{a,e}=\Omega_{f_e}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Both defining functions $|z|+|w|$ and $(1-e)|\Im z|+|w|$ are seminorms on $\R^4$, hence convex; $D_{a,e}$ is the intersection of two open convex sets, contained in $D_0$, and it contains $(x,0)$ for $|x|<1$ because $0<1-ae$.
Both inequalities are invariant under conjugation.
(b) Since $|\Im z|\le|z|$, $ae+(1-e)|\Im z|-|z|\le e(a-|z|)$, and $e(a-r)\le ae(1-r)$ for $r\ge0$.
(c) $(z,w)\in D_{a,e}$ if and only if $|w|<\min\{1-|z|,\,1-ae-(1-e)|\Im z|\}=f_e(z)$, and $f_e>0$ exactly on $\Disk$ by (b).
\end{proof}

By Lemmas~\ref{lem:hartogs} and~\ref{lem:domain}, $K_{D_{a,e}}((p,0),(q,0))=k_e(p,q)/(2\pi^2)$, where $k_e$ is the reproducing kernel of $H_{f_e}$; and $k_e(x,-x)\in\R$ for real $x$ by Lemma~\ref{lem:basic}(b).

\section{First proof: polar coordinates and a closed form}
\label{sec:proof-polar}

In this section $0<a<1$ is fixed, $0<e\le1/4$, $x_e=1-e^2$, and
\[
M_0=G(a),\qquad M_1=G'(a),\qquad F(z)=\Re\bigl[G(\bar z)\,G(-z)\bigr],\qquad
L_e=\int_\Disk 2f(z)h(z)F(z)\dm(z).
\]
Define
\begin{equation}
\label{eq:Ia}
I(a)=\int_0^a\sqrt{r(a-r)}\,(a-r)(1-r)\,\Re\frac{(1-ir)^2}{(1+ir)^8}\,dr .
\end{equation}

\subsection{Reduction to the first variation}

\begin{proposition}
\label{prop:reduction}
$|k_e(x_e,-x_e)-L_e|\le C_ae^2$ with $C_a=24+\tfrac76a^2M_0^2+\tfrac1{12}a^2M_0M_1$.
For $a=3/4$, $C_a=41416728<2^{26}$.
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:perturb} with $\lambda=dm$, $\varphi_0=f$, $\varphi_1=f_e$, $c=1-ae$ and $\theta=1-c^2\le2ae\le\frac12$; then $\theta/(1-\theta)\le4ae$.
Here $\nu=(2fh-h^2)\dm$, supported in $\{|z|\le a\}$, with $0\le2fh-h^2\le2fh\le2aef^2$, so $\nu(\Disk)\le ae/6$ by Lemma~\ref{lem:radial}.
With $k_0(p,q)=G(p\bar q)$, $p=x$ and $q=-x$,
\[
k_e(x,-x)=G(-x^2)+V(x)+\mathcal R,\qquad V(x)=\int_\Disk G(-xz)\,G(x\bar z)\,(2fh-h^2)\dm .
\]
The substitution $z\mapsto\bar z$, which preserves $f$ and $h$, conjugates the integrand of $V(x)$, so $V(x)$ is real; hence so is $\mathcal R$.
On $\supp\nu$ we have $|xz|\le a$, so $|G(-xz)|,|G(x\bar z)|\le M_0$ for $0\le x\le1$.
\begin{enumerate}
\item[(i)] $0<G(-x_e^2)=12(1-x_e^2)/(1+x_e^2)^4\le12e^2(2-e^2)\le24e^2$.
\item[(ii)] $\|k_{0,\pm x}\|_{L^2(\nu)}^2\le M_0^2\nu(\Disk)\le M_0^2ae/6$, so $|\mathcal R|\le4ae\cdot M_0^2ae/6=\frac23a^2M_0^2e^2$.
\item[(iii)] $0\le h\le ae$ gives $\bigl|\int G(-x_ez)G(x_e\bar z)h^2\dm\bigr|\le M_0^2(ae)^2m(\Disk)=\frac12a^2M_0^2e^2$.
\item[(iv)] For $|z|\le a$ and $0\le x\le1$, $\bigl|\frac{d}{dx}[G(-xz)G(x\bar z)]\bigr|\le2aM_0M_1$, so
\[
\bigl|G(-x_ez)G(x_e\bar z)-G(-z)G(\bar z)\bigr|\le2aM_0M_1e^2 .
\]
Since $\int2fh\dm\le ae/6$, replacing $x_e$ by $1$ in $\int2fh\,G(-x_ez)G(x_e\bar z)\dm$ changes it by at most $\frac13a^2M_0M_1e^3\le\frac1{12}a^2M_0M_1e^2$.
\end{enumerate}
Since $k_e(x_e,-x_e)$ is real, taking real parts gives the bound.
For $a=3/4$: $C_a=24+18966528+22450176=41416728$.
\end{proof}

\subsection{The angular limit}

\begin{proposition}
\label{prop:limit}
$\displaystyle\lim_{e\to0^+}e^{-3/2}L_e=\frac{384\sqrt2}{\pi}\,I(a)$.
Consequently $\displaystyle\lim_{e\to0^+}e^{-3/2}k_e(x_e,-x_e)=\frac{384\sqrt2}{\pi}\,I(a)$.
\end{proposition}

\begin{proof}
Use polar coordinates $z=re^{i\theta}$.
On each of the two half-circles write $\theta=\sigma\frac\pi2+t$ with $\sigma\in\{1,-1\}$ and $|t|\le\frac\pi2$; then $|\Im z|=r\cos t$ and
\[
h=\bigl[ae-r+(1-e)r\cos t\bigr]_+=e\,H_e(r,u),\qquad t=\sqrt e\,u,
\]
where
\[
H_e(r,u)=\Bigl[a-r-(1-e)\,r\,\frac{1-\cos(\sqrt e\,u)}{e}\Bigr]_+ .
\]
Extend $H_e(r,\cdot)$ by $0$ to $|u|>\pi/(2\sqrt e)$.
Since $h=0$ for $r\ge a$ and $dm=r\,dr\,d\theta/(2\pi)$,
\begin{equation}
\label{eq:polar}
e^{-3/2}L_e=\frac1\pi\int_0^a(1-r)\,r\,\Phi_e(r)\,dr,\qquad
\Phi_e(r)=\sum_{\sigma=\pm1}\int_\R H_e(r,u)\,F\bigl(re^{i(\sigma\pi/2+\sqrt e\,u)}\bigr)\,du .
\end{equation}
\emph{Domination.} Let $0<r<a$.
We have $0\le H_e\le a-r\le1$.
On $|t|\le\pi$, $1-\cos t=2\sin^2(t/2)\ge2t^2/\pi^2$, and $1-e\ge\frac12$; so $H_e(r,u)>0$ forces $r u^2/\pi^2<a-r$, that is, $|u|<\pi\sqrt{(a-r)/r}$.
On $\{|z|\le a\}$, $|F|\le M_0^2$.
Hence the integrand of~\eqref{eq:polar}, as a function of $(r,u)$, is bounded by $2M_0^2\,r\,\mathbf 1\{|u|<\pi\sqrt{(a-r)/r}\}$, which is integrable on $(0,a)\times\R$ because $\int_0^ar\cdot2\pi\sqrt{(a-r)/r}\,dr<\infty$.

\emph{Pointwise limit.} For fixed $(r,u)$, $(1-\cos(\sqrt eu))/e\to u^2/2$, so $H_e(r,u)\to H_0(r,u)=[a-r-ru^2/2]_+$, and $F(re^{i(\sigma\pi/2+\sqrt eu)})\to F(\sigma ir)$.
By dominated convergence $e^{-3/2}L_e\to\frac1\pi\int_0^a(1-r)\,r\,\Phi_0(r)\,dr$, where
\[
\Phi_0(r)=\sum_{\sigma=\pm1}F(\sigma ir)\int_\R H_0(r,u)\,du,\qquad
\int_\R\Bigl[a-r-\frac{ru^2}2\Bigr]_+du=\frac{4\sqrt2}3\,\frac{(a-r)^{3/2}}{\sqrt r}.
\]
For $z=\sigma ir$ we have $G(\bar z)G(-z)=G(-\sigma ir)^2$, and the two values are complex conjugates, so
\[
F(\pm ir)=\Re G(-ir)^2=144\,\Re\frac{(1-ir)^2}{(1+ir)^8}.
\]
Collecting the factors, $\frac1\pi\cdot2\cdot144\cdot\frac{4\sqrt2}3=\frac{384\sqrt2}\pi$, which proves the first claim.
The second follows from Proposition~\ref{prop:reduction}, because $C_ae^2=o(e^{3/2})$.
\end{proof}

\subsection{Closed-form evaluation}

\begin{lemma}
\label{lem:semicircle}
For $a>0$ and real $s>0$,
\[
F_0(s):=\int_0^a\frac{\sqrt{r(a-r)}}{s+ir}\,dr=\pi\Bigl(\sqrt{s(s+ia)}-s-\frac{ia}2\Bigr),
\]
where the square root has positive real part.
\end{lemma}

\begin{proof}
Substitute $r=\frac a2(1+\cos\theta)$, $0\le\theta\le\pi$: then $\sqrt{r(a-r)}=\frac a2\sin\theta$ and $s+ir=A+B\cos\theta$ with $A=s+\frac{ia}2$, $B=\frac{ia}2$, so
\[
F_0(s)=\frac{a^2}4\int_0^\pi\frac{\sin^2\theta}{A+B\cos\theta}\,d\theta .
\]
Here $\Re(A+B\cos\theta)=s>0$.
The substitution $\tau=\tan(\theta/2)$ gives
\[
\int_0^\pi\frac{d\theta}{A+B\cos\theta}=\int_0^\infty\frac{2\,d\tau}{(s+ia)+s\tau^2}=\frac2s\int_0^\infty\frac{d\tau}{\tau^2+\gamma^2}=\frac{\pi}{s\gamma}=\frac{\pi}{\sqrt{s(s+ia)}},
\]
where $\gamma=\sqrt{1+ia/s}$ has $\Re\gamma>0$; the identity $\int_0^\infty d\tau/(\tau^2+\gamma^2)=\pi/(2\gamma)$ holds for $\gamma>0$ and extends to $\{\Re\gamma>0\}$ by analytic continuation (on every compact subset of $\{\Re\gamma>0\}$ the integrand is uniformly bounded by $C/(1+\tau^2)$), and $s\gamma$ is the root of $s(s+ia)$ with positive real part.
Writing $1-\cos^2\theta=-B^{-2}(A+B\cos\theta)(B\cos\theta-A)+(B^2-A^2)B^{-2}$ and using $A^2-B^2=s(s+ia)$ and $\int_0^\pi(B\cos\theta-A)\,d\theta=-\pi A$,
\[
\int_0^\pi\frac{\sin^2\theta}{A+B\cos\theta}\,d\theta=\frac{\pi}{B^2}\Bigl(A-\sqrt{s(s+ia)}\Bigr).
\]
Since $\frac{a^2}4=-B^2$, the lemma follows.
\end{proof}

For $0<a<1$ define $p_0(a),\dots,p_4(a)$ and $b_0(a),b_1(a),\dots$ by
\begin{equation}
\label{eq:pb}
\sum_{j=0}^4p_j(a)\,u^j=\bigl(a+i(u-1)\bigr)\bigl(1+i(u-1)\bigr)(2-u)^2,
\qquad
\sum_{n\ge0}b_n(a)\,y^n=\sqrt{(1+y)\Bigl(1+\frac{y}{1+ia}\Bigr)},
\end{equation}
the second with $b_0=1$, as a power series near $y=0$.
Explicitly $p_0=(4-4i)(a-i)$, $p_1=-4\bigl(a(1-2i)-3-2i\bigr)$, $p_2=(1-i)\bigl(a(3-2i)-4-9i\bigr)$, $p_3=i(a+1-6i)$ and $p_4=-1$.

\begin{proposition}
\label{prop:closed}
For $0<a<1$,
\[
I(a)=\pi\,\Re\Bigl[\sqrt{1+ia}\,\sum_{j=0}^4(-1)^{7-j}\,p_j(a)\,b_{7-j}(a)\Bigr],
\]
with the root of positive real part.
For $a=3/4$ the coefficients are listed in Table~\ref{tab:coeffs}, and
\[
\sum_{j=0}^4(-1)^{7-j}p_jb_{7-j}=\frac{-1657185831-2564576883\,i}{500000000000},\qquad
\sqrt{1+\tfrac34i}=\frac{3+i}{2\sqrt2},
\]
\begin{gather*}
I\bigl(\tfrac34\bigr)=-\frac{240698061\,\pi}{100000000000\sqrt2}=-0.0053469665\ldots,\\
\Lambda:=\frac{384\sqrt2}{\pi}\,I\bigl(\tfrac34\bigr)=-\frac{722094183}{781250000}=-0.92428055424 .
\end{gather*}
\end{proposition}

\begin{proof}
Since $(a-r)(1-r)$ is real, $I(a)=\Re\int_0^a\sqrt{r(a-r)}\,(a-r)(1-r)(1-ir)^2(1+ir)^{-8}\,dr$.
Put $u=1+ir$; then $r=-i(u-1)$, $a-r=a+i(u-1)$, $1-r=1+i(u-1)$ and $1-ir=2-u$, so
\[
(a-r)(1-r)\frac{(1-ir)^2}{(1+ir)^8}=\sum_{j=0}^4p_j(a)\,(1+ir)^{j-8}.
\]
Differentiating Lemma~\ref{lem:semicircle} under the integral sign (justified near $s=1$ since $|s+ir|\ge s\ge 1/2$ for $s\ge 1/2$ and $r\in[0,a]$) gives, for $m\ge1$,
\[
\int_0^a\frac{\sqrt{r(a-r)}}{(s+ir)^m}\,dr=\frac{(-1)^{m-1}}{(m-1)!}\,F_0^{(m-1)}(s).
\]
With $m=8-j\ge4$, only the term $\pi\sqrt{s(s+ia)}$ of $F_0$ contributes.
Near $s=1$ write $s=1+y$; then $s(s+ia)=(1+ia)(1+y)(1+y/(1+ia))$, and the principal root equals $\sqrt{1+ia}\sum_nb_n(a)y^n$ for small $|y|$, since both sides are continuous, nonvanishing, agree at $y=0$ and have the same square.
Hence $F_0^{(n)}(1)/n!=\pi\sqrt{1+ia}\,b_n(a)$ for $n\ge2$, and
\[
\int_0^a\sqrt{r(a-r)}\,(1+ir)^{j-8}\,dr=(-1)^{7-j}\,\pi\sqrt{1+ia}\;b_{7-j}(a).
\]
Summing over $j$ gives the formula.
For $a=3/4$ the sum of the five products in Table~\ref{tab:coeffs} is the displayed Gaussian rational; $\bigl((3+i)/(2\sqrt2)\bigr)^2=1+\frac34i$; and $\Re\bigl[(3+i)(\alpha+i\beta)\bigr]=3\alpha-\beta$ with $\alpha=-1657185831/(5\cdot10^{11})$, $\beta=-2564576883/(5\cdot10^{11})$ gives $3\alpha-\beta=-240698061/(5\cdot10^{10})$.
Finally $\frac{384\sqrt2}\pi\cdot\bigl(-\frac{240698061\,\pi}{10^{11}\sqrt2}\bigr)=-\frac{384\cdot240698061}{10^{11}}=-\frac{722094183}{781250000}$.
\end{proof}

\begin{table}[t]
\centering
\small
\caption{The coefficients of Proposition~\ref{prop:closed} for $a=3/4$. All decimals are exact (the denominators are products of powers of $2$ and $5$).}
\label{tab:coeffs}
\begin{tabular}{@{}cccc@{}}
\toprule
$j$ & $p_j(3/4)$ & $7-j$ & $b_{7-j}(3/4)$ \\
\midrule
$0$ & $-1-7i$ & $7$ & $0.01266272411976+0.01017973990368\,i$ \\
$1$ & $9+14i$ & $6$ & $-0.013696525908-0.015712419744\,i$ \\
$2$ & $-\frac{49}4-\frac{35}4i$ & $5$ & $0.0126631548+0.0228993264\,i$ \\
$3$ & $6+\frac74i$ & $4$ & $-0.0084033-0.0309744\,i$ \\
$4$ & $-1$ & $3$ & $0.000036+0.038448\,i$ \\
\midrule
\multicolumn{3}{@{}l}{$\sum_j(-1)^{7-j}p_jb_{7-j}$} & $-0.003314371662-0.005129153766\,i$ \\
\bottomrule
\end{tabular}
\end{table}

As fractions, $b_3=\frac9{250000}+\frac{2403}{62500}i$, $b_4=-\frac{84033}{10^7}-\frac{19359}{625000}i$, $b_5=\frac{31657887}{25\cdot10^8}+\frac{14312079}{625\cdot10^6}i$, $b_6=-\frac{3424131477}{25\cdot10^{10}}-\frac{491013117}{3125\cdot10^7}i$ and $b_7=\frac{158284051497}{125\cdot10^{11}}+\frac{31811687199}{3125\cdot10^9}i$; the first coefficients are $b_1=\frac{41}{50}-\frac6{25}i$ and $b_2=\frac{63}{5000}-\frac{27}{625}i$.

\subsection{An explicit range of parameters}

\begin{proposition}
\label{prop:explicit}
Let $a=3/4$, $0<e\le2^{-256}$ and $U=2^{18}$.
Then
\[
\bigl|e^{-3/2}k_e(x_e,-x_e)-\Lambda\bigr|\le B(e):=2^{34}\sqrt e+2^{-18}+8U\bigl(2^{26}eU^4+2^{31}\sqrt e\,U\bigr).
\]
The function $B$ is increasing, and $B(2^{-256})=2^{-18}+2^{-58}+2^{-94}+2^{-137}<\frac1{16}$.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:reduction}, $|e^{-3/2}k_e(x_e,-x_e)-e^{-3/2}L_e|\le2^{26}\sqrt e\le2^{34}\sqrt e$; we use the weaker constant $2^{34}$ so that $B$ is exactly the quantity evaluated by \texttt{verify.py} (Section~\ref{sec:repro}).
By~\eqref{eq:polar} and the proof of Proposition~\ref{prop:limit}, $|e^{-3/2}L_e-\Lambda|\le\frac1\pi\int_0^a(1-r)\,r\,|\Phi_e(r)-\Phi_0(r)|\,dr$.
We use $M_0^2=5376^2<2^{26}$ and the bound $\bigl|\frac{d}{d\theta}F(re^{i\theta})\bigr|\le2rM_0M_1\le\frac32\cdot5376\cdot89088<2^{31}$ for $r\le a$.

\emph{Small radii, $0<r<d:=2^{-32}$.}
The $u$-support of $H_e(r,\cdot)$ has length at most $2\pi/\sqrt r$ and that of $H_0(r,\cdot)$ at most $2\sqrt2/\sqrt r$; both functions are at most $1$.
Hence $|\Phi_e(r)|+|\Phi_0(r)|\le2\cdot2\cdot2^{26}\cdot2\pi r^{-1/2}$, and these radii contribute at most $\frac1\pi\int_0^dr\cdot2^{29}\pi r^{-1/2}\,dr=\frac23\,2^{29}d^{3/2}<2^{-18}$.

\emph{Large radii, $d\le r<a$.}
Both supports lie in $[-U,U]$, since $\pi\sqrt{a/d}<\pi\,2^{16}<U$ and $\sqrt{2/d}<U$; and $\sqrt e\,U\le 2^{-110}<\pi/2$.
For $|u|\le U$, with $t=\sqrt eu$, the expression inside the brackets defining $H_e$ minus that defining $H_0$ is
\[
r\Bigl(\frac{u^2}2-\frac{1-\cos t}{e}\Bigr)+r(1-\cos t)\in\Bigl[0,\ re\Bigl(\frac{u^4}{24}+\frac{u^2}2\Bigr)\Bigr],
\]
by $\frac{t^2}2-\frac{t^4}{24}\le1-\cos t\le\frac{t^2}2$; as the positive part is $1$-Lipschitz, $|H_e-H_0|\le eU^4$.
The angular displacement $\sqrt eu$ changes $F$ by at most $2^{31}\sqrt eU$.
So $|\Phi_e(r)-\Phi_0(r)|\le2\cdot2U\bigl(2^{26}eU^4+2^{31}\sqrt eU\bigr)$, and these radii contribute at most $\frac1\pi\int_0^ar\,dr\cdot4U(\cdots)\le8U(\cdots)$.

Adding the three bounds proves the inequality.
Each term of $B$ increases with $e$.
At $e=2^{-256}$ the terms are $2^{34}\cdot2^{-128}=2^{-94}$, $2^{-18}$, $8U\cdot2^{26}eU^4=2^{-137}$ and $8U\cdot2^{31}\sqrt eU=2^{-58}$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main}(a)}

The first assertions are Lemma~\ref{lem:domain}(a).
Let $0<e\le2^{-256}$.
By Propositions~\ref{prop:closed} and~\ref{prop:explicit}, $e^{-3/2}k_e(x_e,-x_e)\le\Lambda+\frac1{16}<-\frac9{10}+\frac1{16}<0$, so $K_{D_e}((x_e,0),(-x_e,0))=k_e(x_e,-x_e)/(2\pi^2)<0$.
The function $x\mapsto K_{D_e}((x,0),(-x,0))$ is real (Lemma~\ref{lem:basic}(b)) and continuous on $[0,x_e]$, and at $x=0$ it equals $K_{D_e}((0,0),(0,0))>0$ (Lemma~\ref{lem:basic}(a)).
By the intermediate value theorem it vanishes at some $0<x<x_e$, and $(\pm x,0)\in D_e$.
\qed

\subsection{An interval check without the closed form}
\label{sec:interval}

The sign of $I(3/4)$ can be certified without Proposition~\ref{prop:closed}.
The program \texttt{verify.py} splits $[0,a]$ into $1024$ equal cells and, on each cell, encloses each factor of the integrand of~\eqref{eq:Ia}, namely $\sqrt{r(a-r)}$, $a-r$, $1-r$ and $\Re(1-ir)^{10}/(1+r^2)^8=\Re\bigl[(1-ir)^2/(1+ir)^8\bigr]$, by an interval with endpoints in $2^{-46}\mathbb Z$, using outward rounding, integer square roots, and Horner's rule for $\sum_{k=0}^5(-1)^k\binom{10}{2k}r^{2k}$.
The interval sum encloses the integral.
The output is
\[
I\bigl(\tfrac34\bigr)\in2^{-46}\,[-404251613164,\,-348727946805]\subset[-0.0057448,\,-0.0049557],
\]
\[
I\bigl(\tfrac14\bigr)\in2^{-46}\,[105553508405,\,106746586821]\subset[0.0015000,\,0.0015170],
\]
so $I(3/4)<-1/250$ and $I(1/4)>1/1000$.
Since $384\sqrt2/\pi>96$, Proposition~\ref{prop:limit} and the proof of Proposition~\ref{prop:explicit} give $e^{-3/2}k_e(x_e,-x_e)\le96\cdot(-348727946805\cdot2^{-46})+B(e)<96\cdot(-\frac1{250})+B(e)<0$ for $0<e\le2^{-256}$; \texttt{verify.py} asserts the sharper bound using the upper endpoint $-348727946805\cdot2^{-46}$ in exact rational arithmetic, with $B(2^{-256})$ as above.
The enclosures contain the values $I(3/4)=-0.0053469665\ldots$ of Proposition~\ref{prop:closed} and $I(1/4)=0.0015085757\ldots$.

\section{Second proof: Cartesian slices and a residue}
\label{sec:proof-cartesian}

This proof was found independently of Section~\ref{sec:proof-polar}; it uses area measure instead of $dm$, Cartesian instead of polar coordinates, and a residue instead of the semicircle integral.
It certifies fixed parameters.
Let $0<a<1$ and $0<e<1$, and put
\[
\kappa(t)=\frac{1+t}{(1-t)^4},\qquad\kappa'(t)=\frac{5+3t}{(1-t)^5},\qquad\kappa''(t)=\frac{28+12t}{(1-t)^6},\qquad\beta(t)=2\kappa(t)\kappa''(t)+2\kappa'(t)^2 .
\]
By Lemma~\ref{lem:radial}, the reproducing kernel of $A^2(\Disk,f^2dA)$ is $k^\sharp(p,q)=G(p\bar q)/(2\pi)=\frac6\pi\kappa(p\bar q)$.
Let $k^\sharp_e$ be that of $A^2(\Disk,f_e^2dA)$; then $K_{D_{a,e}}((p,0),(q,0))=k^\sharp_e(p,q)/\pi$.
Let $\nu^\sharp=(f^2-f_e^2)\,dA$ and
\[
\tilde\tau=\int\kappa(|z|^2)\,d\nu^\sharp,\qquad
\tilde\sigma=\int\kappa(|z|)^2\,d\nu^\sharp,\qquad
\tilde V=\int P\,d\nu^\sharp,\qquad P(z)=\Re\bigl[\kappa(\bar z)\kappa(-z)\bigr].
\]

\subsection{The boundary limit}

\begin{lemma}
\label{lem:boundary}
If $\frac6\pi\tilde\tau<1$, put $\tilde R=\frac{(6/\pi)\,\tilde\tau\,\tilde\sigma}{1-(6/\pi)\tilde\tau}$.
Then
\[
\tilde V-\tilde R\le\liminf_{x\to1^-}\frac{\pi^2}{36}\,k^\sharp_e(x,-x)\le\limsup_{x\to1^-}\frac{\pi^2}{36}\,k^\sharp_e(x,-x)\le\tilde V+\tilde R .
\]
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:perturb} with $\lambda=dA$ and $\theta=\int k^\sharp(z,z)\,d\nu^\sharp=\frac6\pi\tilde\tau$.
For $0\le x<1$,
$k^\sharp_e(x,-x)=k^\sharp(x,-x)+\frac{36}{\pi^2}\int\kappa(-xz)\kappa(x\bar z)\,d\nu^\sharp+\mathcal R(x)$.
Since $\kappa$ has positive Taylor coefficients, $|k^\sharp(z,\pm x)|\le\frac6\pi\kappa(|z|)$, so $\|k^\sharp_{\pm x}\|^2_{L^2(\nu^\sharp)}\le\frac{36}{\pi^2}\tilde\sigma$ and $|\mathcal R(x)|\le\frac{36}{\pi^2}\tilde R$.
As $x\to1^-$, $k^\sharp(x,-x)=\frac6\pi(1-x^2)(1+x^2)^{-4}\to0$; and since $\nu^\sharp$ is a finite measure supported in $\{|z|\le a\}$, the middle term tends to $\frac{36}{\pi^2}\int\kappa(-z)\kappa(\bar z)\,d\nu^\sharp=\frac{36}{\pi^2}\tilde V$, the integral being real because $\nu^\sharp$ is invariant under $z\mapsto\bar z$.
Finally $k^\sharp_e(x,-x)$ is real.
\end{proof}

\subsection{Integration across a slice}

For $0<y<a$ put
\[
c=e(a-y),\qquad s=y+c=ae+(1-e)y,\qquad X=\sqrt{c^2+2cy},\qquad
L(y)=\frac{4\sqrt2}3\,c^{3/2}(1-y)\sqrt y .
\]

\begin{lemma}
\label{lem:slice}
In the quadrant $\{\Re z\ge0,\ \Im z>0\}$, the density of $\nu^\sharp$ with respect to $dA$ at $z=x+iy$ equals $(1-|z|)^2-(1-s)^2$ if $y<a$ and $0\le x<X$, and $0$ otherwise.
It is invariant under $z\mapsto-z$ and $z\mapsto\bar z$.
For $0<y<a$,
\[
D(y):=\int_0^X\Bigl[\bigl(1-\sqrt{x^2+y^2}\bigr)^2-(1-s)^2\Bigr]dx=Xs-\frac23X^3-y^2\arsinh\frac Xy\ \ge0,
\]
and
\begin{enumerate}
\item[(a)] if $c\le y$, then $X^2\le3cy$, $D\le(3/2)^{3/2}L$ and $|D-L|\le\frac{14\sqrt3}5\,c^{5/2}y^{-1/2}$;
\item[(b)] if $c>y$, then $X\le\sqrt3\,c$, $D\le2\sqrt3\,c^2$ and $L\le\frac{4\sqrt2}3c^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $\Im z=y\ge0$, $f_e(z)=\min\{1-|z|,1-s\}$, so $f^2-f_e^2=(1-|z|)^2-(1-s)^2$ when $|z|<s$ and $0$ otherwise.
If $y\ge a$ then $s\le y\le|z|$; if $y<a$ then $|z|<s$ if and only if $x^2<s^2-y^2=X^2$.
The symmetries follow from Lemma~\ref{lem:domain}(b).
The formula for $D$ follows from the antiderivative
\[
\frac{x^3}3+y^2x-x\sqrt{x^2+y^2}-y^2\arsinh\frac xy-(s^2-2s)\,x
\]
of the integrand, evaluated at $x=X$ with $\sqrt{X^2+y^2}=s$; the integrand is nonnegative.
With $\zeta=X/y$ we have $s=y\sqrt{1+\zeta^2}$ and $D=y^2\Psi(\zeta)-\frac23y^3\zeta^3$, where $\Psi(\zeta)=\zeta\sqrt{1+\zeta^2}-\arsinh\zeta$.
Since $\Psi'(\zeta)=2\zeta^2/\sqrt{1+\zeta^2}\in[2\zeta^2-\zeta^4,2\zeta^2]$, we get $\frac23\zeta^3-\frac15\zeta^5\le\Psi(\zeta)\le\frac23\zeta^3$, hence
\[
D\le\frac23\,y^2(1-y)\zeta^3=\frac23(1-y)\frac{X^3}y=L\,\bigl(1+\tfrac v2\bigr)^{3/2},\qquad v=\frac cy,
\]
and $D\ge\frac23(1-y)X^3/y-\frac15y^2\zeta^5$.

(a) If $v\le1$, then $X^2=cy(2+v)\le3cy$ and $D\le(3/2)^{3/2}L$.
Moreover $L=\frac23y^2(1-y)(2v)^{3/2}$ and $\zeta^2=2v+v^2$, so
$0\le\frac23(1-y)X^3/y-L\le\frac23y^2v^{3/2}\bigl((2+v)^{3/2}-2^{3/2}\bigr)\le\sqrt3\,y^2v^{5/2}$,
using $(2+v)^{3/2}-2^{3/2}\le\frac{3\sqrt3}2v$ for $0\le v\le1$; and $\frac15y^2\zeta^5\le\frac15y^2(3v)^{5/2}=\frac{9\sqrt3}5y^2v^{5/2}$.
Hence $|D-L|\le(\sqrt3+\frac{9\sqrt3}5)\,y^2v^{5/2}=\frac{14\sqrt3}5c^{5/2}y^{-1/2}$.

(b) If $c>y$, then $X^2\le3c^2$; on $[0,X]$ the integrand is $(s-|z|)(2-s-|z|)\le2c$ because $|z|\ge y$; so $D\le2cX\le2\sqrt3c^2$; and $L\le\frac{4\sqrt2}3c^{3/2}\sqrt c$.
\end{proof}

\subsection{Main term and error terms}

\begin{lemma}
\label{lem:split}
$\tilde V=\frac{16\sqrt2}3\,e^{3/2}\,I(a)+E_1+E_2$, where
\[
|E_1|\le2\int_0^a\beta(s)\,X^2D\,dy,\qquad|E_2|\le4\int_0^a|D-L|\,dy,
\]
and $\tilde\tau\le4\int_0^a\kappa(s^2)D\,dy$, $\tilde\sigma\le4\int_0^a\kappa(s)^2D\,dy$.
\end{lemma}

\begin{proof}
$P$ is even in $\Re z$ and in $\Im z$ (each reflection permutes or conjugates the two factors), so by Lemma~\ref{lem:slice} $\tilde V=4\int_0^a\int_0^XP(x+iy)\,w\,dx\,dy$ with $w$ the density.
Since $\partial_xP(iy)=0$, Taylor's formula gives $|P(x+iy)-P(iy)|\le\frac{x^2}2\max_{0\le\xi\le x}|\partial_x^2P(\xi+iy)|$.
Now $\partial_x^2[\kappa(\bar z)\kappa(-z)]=\kappa''(\bar z)\kappa(-z)-2\kappa'(\bar z)\kappa'(-z)+\kappa(\bar z)\kappa''(-z)$, whose modulus is at most $\beta(|z|)$ by positivity of the Taylor coefficients, and $\beta(|z|)\le\beta(s)$ on the slice because $|z|<s$ and $\beta$ is increasing.
This bounds $E_1=4\int\!\!\int(P(x+iy)-P(iy))\,w\,dx\,dy$.
Next, $4\int_0^aP(iy)D\,dy=4\int_0^aP(iy)L\,dy+E_2$ with $|P(iy)|\le|\kappa(-iy)|^2=(1+y^2)^{-3}\le1$.
Since $\kappa(-iy)^2=(1-iy)^2/(1+iy)^8$ and $c^{3/2}=e^{3/2}(a-y)^{3/2}$,
\[
4\int_0^aP(iy)L(y)\,dy=4\cdot\frac{4\sqrt2}3\,e^{3/2}\int_0^a(a-y)^{3/2}(1-y)\sqrt y\,\Re\frac{(1-iy)^2}{(1+iy)^8}\,dy=\frac{16\sqrt2}3\,e^{3/2}I(a).
\]
The bounds for $\tilde\tau$ and $\tilde\sigma$ follow from $|z|<s$ on the support and the monotonicity of $\kappa$.
\end{proof}

Note that $2\pi\cdot\frac{36}{\pi^2}\cdot\frac{16\sqrt2}3=\frac{384\sqrt2}\pi$, so Lemmas~\ref{lem:boundary} and~\ref{lem:split} are consistent with Proposition~\ref{prop:limit} after the change of normalization $k_e=2\pi k^\sharp_e$.

\subsection{The residue}

\begin{lemma}
\label{lem:residue}
Let $0<a<1$ and let $\Gamma(y)=y\sqrt{1-a/y}$ with the principal root; $\Gamma$ is holomorphic on $\C\setminus[0,a]$ and $\Gamma(y)\sim y$ at infinity.
Then
\[
I(a)=\pi\,\Re\operatorname*{Res}_{y=i}\Bigl[\Gamma(y)\,\frac{(1-y)(a-y)(1-iy)^2}{(y-i)^8}\Bigr].
\]
For rational $a\in(0,1)$, writing the residue as $\sqrt{1+ia}\,(\alpha+i\beta)$ with $\alpha,\beta\in\mathbb Q$,
\[
a=\tfrac34:\ \ \alpha+i\beta=\frac{-1657185831-2564576883\,i}{500000000000},\qquad
a=\tfrac14:\ \ \alpha+i\beta=\frac{19803475-30492353\,i}{49433741312},
\]
and the sign of $I(a)$ is the sign of $\alpha\sqrt{1+a^2}+\alpha-a\beta$, which is negative for $a=3/4$ and positive for $a=1/4$.
\end{lemma}

\begin{proof}
For $0<y<a$ the boundary values of $\Gamma$ from above and below are $\pm i\sqrt{y(a-y)}$.
Since $(1+iy)^8=(y-i)^8$, $I(a)=\Re\int_0^a\sqrt{y(a-y)}\,\Theta(y)\,dy$ with $\Theta(y)=(1-y)(a-y)(1-iy)^2(y-i)^{-8}$.
The function $\Gamma\Theta$ is holomorphic off $[0,a]\cup\{i\}$ and is $O(|y|^{-3})$ at infinity, so the residue theorem on a large circle, with a counterclockwise contour shrinking onto the slit (running from $a$ to $0$ along the upper edge and from $0$ to $a$ along the lower edge), gives $-2i\int_0^a\sqrt{y(a-y)}\,\Theta\,dy=-2\pi i\operatorname{Res}_{y=i}[\Gamma\Theta]$.
The residue is the coefficient of $\eta^7$ in the expansion of $\Gamma(i+\eta)(1-i-\eta)(a-i-\eta)(2-i\eta)^2$; for rational $a$, $\Gamma(i+\eta)/\sqrt{1+ia}$ has a power series with coefficients in $\mathbb Q(i)$ (for general $a$ in $\mathbb Q(i,a)$), and the program \texttt{independent.py} computes it exactly.
With $\sqrt{1+ia}=\mu+i\mu'$, $\mu=\sqrt{(\rho+1)/2}$, $\mu'=a/(2\mu)$ and $\rho=\sqrt{1+a^2}$, we get $\Re[(\mu+i\mu')(\alpha+i\beta)]=\bigl((\rho+1)\alpha-a\beta\bigr)/(2\mu)$, and the sign is decided exactly by comparing squares.
\end{proof}

For $a=3/4$ the Gaussian rational $\alpha+i\beta$ is the same as the sum in Proposition~\ref{prop:closed}, obtained there by a different route.

\subsection{Certified enclosures}

Fix $(a,e)$ with $a\in\{\frac34,\frac14\}$ and $e\in\{10^{-6},2^{-256}\}$.
Let $y_1=ea/(1+e)$, so that $c\le y$ exactly when $y\ge y_1$.
On $[y_1,a)$ use Lemma~\ref{lem:slice}(a), with $D\le(3/2)^{3/2}L=2\sqrt3\,e^{3/2}(a-y)^{3/2}(1-y)\sqrt y$, $X^2\le3e(a-y)y$ and $c\le ea$.
On $(0,y_1)$, an interval of length at most $ea$, use Lemma~\ref{lem:slice}(b) with $c\le ea$ and $s<2c\le2ea$.
Extending the nonnegative majorants from $[y_1,a)$ to $[0,a]$, Lemma~\ref{lem:split} gives
\begin{align*}
|E_1|&\le12\sqrt3\,e^{5/2}\int_0^a\beta(s)\,y^{3/2}(1-y)(a-y)^{5/2}\,dy+12\sqrt3\,\beta(2ea)\,(ea)^5,\\
|E_2|&\le\tfrac{112\sqrt3}5\,a^3e^{5/2}+4\bigl(2\sqrt3+\tfrac{4\sqrt2}3\bigr)(ea)^3,\\
\tilde\tau&\le8\sqrt3\,e^{3/2}\int_0^a\kappa(s^2)\sqrt y\,(1-y)(a-y)^{3/2}\,dy+8\sqrt3\,(ea)^3\kappa\bigl((2ea)^2\bigr),\\
\tilde\sigma&\le8\sqrt3\,e^{3/2}\int_0^a\kappa(s)^2\sqrt y\,(1-y)(a-y)^{3/2}\,dy+8\sqrt3\,(ea)^3\kappa(2ea)^2,
\end{align*}
where $s=s(y)=ae+(1-e)y$.
In each remaining integral the integrand is a product of a nondecreasing factor ($\beta(s)y^{3/2}$, $\kappa(s^2)\sqrt y$ or $\kappa(s)^2\sqrt y$) and a nonincreasing factor ($(1-y)(a-y)^{5/2}$ or $(1-y)(a-y)^{3/2}$), both nonnegative; so the sum over $600$ equal cells of (nondecreasing factor at the right endpoint) $\times$ (nonincreasing factor at the left endpoint) $\times$ (cell length) is an upper bound.
The program \texttt{independent.py} evaluates these upper sums in exact rational arithmetic by rounding each cell summand up to a multiple of $2^{-96}$, encloses square roots by integer square roots at precision $2^{-96}$ and $\pi$ by $3<\pi<\frac{22}7$, encloses the main term $\frac{16\sqrt2}3e^{3/2}\,\pi\,\Re[\sqrt{1+ia}(\alpha+i\beta)]$ directly from these interval endpoints via Lemma~\ref{lem:residue}, and checks $\frac6\pi\tilde\tau<1$.
Table~\ref{tab:certified} lists the resulting bounds, divided by $e^{3/2}$ and rounded outward; the final column is combined from the unrounded exact rational bounds before rounding outward.

\begin{table}[t]
\centering
\small
\setlength{\tabcolsep}{5pt}
\caption{Certified bounds of Section~\ref{sec:proof-cartesian}, divided by $e^{3/2}$ and rounded outward. ``Main'' encloses $\frac{16\sqrt2}3I(a)$. The last column is an upper bound for $(\tilde V+\tilde R)/e^{3/2}$ when $a=3/4$ and a lower bound for $(\tilde V-\tilde R)/e^{3/2}$ when $a=1/4$, computed from the unrounded exact rational bounds before outward rounding.}
\label{tab:certified}
\begin{tabular}{@{}llccccc@{}}
\toprule
$e$ & $a$ & main & $|E_1|\le$ & $|E_2|\le$ & $\tilde R\le$ & bound \\
\midrule
$10^{-6}$ & $3/4$ & $[-0.040346,-0.038511]$ & $1.7\cdot10^{-2}$ & $1.7\cdot10^{-5}$ & $9.5\cdot10^{-7}$ & $\le-0.021657$ \\
$10^{-6}$ & $1/4$ & $[0.010865,0.011383]$ & $2.9\cdot10^{-7}$ & $6.1\cdot10^{-7}$ & $9.8\cdot10^{-12}$ & $\ge0.010864$ \\
$2^{-256}$ & $3/4$ & $[-0.040346,-0.038511]$ & $1.5\cdot10^{-73}$ & $1.5\cdot10^{-76}$ & $2.5\cdot10^{-113}$ & $\le-0.038511$ \\
$2^{-256}$ & $1/4$ & $[0.010865,0.011383]$ & $2.5\cdot10^{-78}$ & $5.3\cdot10^{-78}$ & $2.5\cdot10^{-118}$ & $\ge0.010865$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Proof of Theorem~\ref{thm:main}(b)}

Let $e\in\{10^{-6},2^{-256}\}$ and $a=3/4$.
By Table~\ref{tab:certified} and Lemmas~\ref{lem:boundary} and~\ref{lem:split}, $\limsup_{x\to1^-}k^\sharp_e(x,-x)<0$.
Hence $K_{D_e}((x,0),(-x,0))=k^\sharp_e(x,-x)/\pi<0$ for all $x<1$ close to $1$, and the intermediate value theorem applies as in the proof of part~(a).
\qed

For $a=1/4$ the same computation gives $\liminf_{x\to1^-}K_{D_{1/4,e}}((x,0),(-x,0))>0$ for both values of $e$; this control shows that the sign in part~(b) comes from the cutoff and not from the normalization.
It does not decide whether $D_{1/4,e}$ is a Lu Qi-Keng domain.

\section{Strongly convex domains with real-analytic boundary}
\label{sec:smooth}

\begin{proof}[Proof of Theorem~\ref{thm:smooth}]
(i) The function $M_t(p,q)=\frac12\bigl(p+q+\sqrt{(p-q)^2+t^2}\bigr)$ is convex on $\R^2$ and $\partial_pM_t,\partial_qM_t\in(0,1)$, so it is increasing in each argument.
The functions $u_t$ and $v_t$ are convex on $\R^4$, as sums of Euclidean norms of vectors such as $(\Re z,\Im z,t)$ and $(\Im z,t)$ plus a constant.
A convex function that is nondecreasing in each argument, composed with convex functions, is convex; so $\rho_t-tR=M_t(u_t,v_t)$ is convex and $C^2$, and $\nabla^2\rho_t\ge\nabla^2(tR)=2tI_4$.
All radicands are at least $t^2>0$, so $\rho_t$ is real analytic.
The symmetry is clear since $|\Im\bar z|=|\Im z|$.

(ii) Each of $tR$, $u_t$, $v_t$ is nondecreasing in $t$, and $M_t(p,q)$ is nondecreasing in $t$, $p$ and $q$; so $\rho_t$ is nondecreasing in $t$.
Since $u_t\ge u_0$, $v_t\ge v_0$ and $M_t\ge\max$, we get $\rho_t\ge\rho_0$.
Conversely $u_t\le u_0+2t$, $v_t\le v_0+2t$ and $M_t(p,q)\le\max\{p,q\}+t/2$, so $\rho_t\le\rho_0+tR+\frac52t$.

(iii) Since $\rho_t\ge\rho_0$ and $D_e=\{\rho_0<1\}$, $D_{e,t}\subset D_e$ is bounded, and it is convex and open.
By (ii), $\rho_t(0)\le ae+\frac52t<1$ for $t<(1-ae)/3$, so $D_{e,t}$ is nonempty.
By convexity, every $P\in\R^4$ with $\rho_t(P)=1$ satisfies the supporting inequality $\nabla\rho_t(P)\cdot P\ge\rho_t(P)-\rho_t(0)=1-\rho_t(0)>0$, so $\nabla\rho_t\ne0$ everywhere on $\{\rho_t=1\}$.
Consequently $1$ is a regular value of $\rho_t$, $\partial D_{e,t}=\{\rho_t=1\}$ is a real-analytic hypersurface, and since $\nabla^2\rho_t\ge 2tI_4$ is positive definite the domain $D_{e,t}$ is strongly convex.
Monotonicity in $t$ gives $D_{e,t}\subset D_{e,t'}$ for $t'<t$, and (ii) shows that every point of $D_e$ lies in $D_{e,t}$ for small $t$.

(iv) By Theorem~\ref{thm:main} there is $x_\ast\in(0,1)$ with $K_{D_e}(P,Q)<0$ for $P=(x_\ast,0)$ and $Q=(-x_\ast,0)$.
By Ramadanov's theorem~\cite{ramadanov1967} (see also~\cite[Theorem~1.4.1]{chen2026lectures}), if $\Omega_j\uparrow\Omega$ then $K_{\Omega_j}\to K_\Omega$ uniformly on compact subsets of $\Omega\times\Omega$.
Every sequence $t_j\downarrow0$ gives an increasing sequence $D_{e,t_j}\uparrow D_e$ by (iii); since every sequence $t_j\to0^+$ has a strictly decreasing subsequence, $K_{D_{e,t}}(P,Q)\to K_{D_e}(P,Q)$ as $t\to0^+$.
Choose $t_1\le(1-ae)/3$ such that $P,Q\in D_{e,t}$ and $K_{D_{e,t}}(P,Q)<0$ for $0<t<t_1$.
For such $t$, the segments from $0$ to $P$ and to $Q$ lie in the convex set $D_{e,t}$, the function $x\mapsto K_{D_{e,t}}((x,0),(-x,0))$ is real and continuous on $[0,x_\ast]$ by Lemma~\ref{lem:basic} and (i), positive at $x=0$, and negative at $x=x_\ast$.
By the intermediate value theorem there exists $x\in(0,x_\ast)$ such that $(\pm x,0)\in D_{e,t}$ and $K_{D_{e,t}}((x,0),(-x,0))=0$.
\end{proof}

\section{Remarks and open questions}
\label{sec:remarks}

\begin{remark}
Propositions~\ref{prop:reduction} and~\ref{prop:limit} hold for every $0<a<1$, so $D_{a,e}$ has interior kernel zeros for all small $e>0$ whenever $I(a)<0$.
By Lemma~\ref{lem:residue}, $I(1/4)>0$, and $\frac{384\sqrt2}\pi I(\frac14)=0.26077\ldots$; for $a=1/4$ the first variation at the nearly antipodal pair is positive.
We have not determined the set of $a$ with $I(a)<0$.
\end{remark}

\begin{remark}
The zero found in Theorem~\ref{thm:main} is at a pair of distinct points of the real slice $\{(x,0)\}$; the diagonal value $K_{D_e}(P,P)$ is always positive.
We have not located the zero numerically, and we have not tried to describe the zero set of $K_{D_e}$.
\end{remark}

The following questions remain open as far as we know.
\begin{enumerate}
\item Is $D_{3/4,e}$ a non-Lu Qi-Keng domain for every $0<e<1$, or for some explicit $e$ that is not small, such as $e=1/10$? Our certified parameters are $e\le2^{-256}$ (first proof) and $e=10^{-6}$ (second proof).
\item Give an explicit $t>0$ in Theorem~\ref{thm:smooth}(iv), or an explicit strongly convex domain in $\C^2$ with a polynomial defining function (rather than a radical semialgebraic smoothing) whose Bergman kernel has interior zeros.
\item Which bounded convex domains in $\C^2$ are Lu Qi-Keng domains? For instance, is there a convex Reinhardt domain in $\C^2$ whose kernel has zeros?
\end{enumerate}

\section{Verification and reproducibility}
\label{sec:repro}

\subsection{Ancillary files and repository}

The ancillary directory of this submission holds two Python programs, \texttt{anc/verify.py} and \texttt{anc/independent.py} (Table~\ref{tab:anc}).
They use only the Python standard library (\texttt{fractions} and \texttt{math}).
The same files, the notes on which Sections~\ref{sec:proof-polar}--\ref{sec:smooth} are based, and the literature notes are in the public repository
\begin{center}
\url{https://github.com/tomato414941/truth-mines}
\end{center}
in the directory \nolinkurl{experiments/lu-qi-keng-bergman-kernel-zeros} at commit
\begin{center}
\texttt{976d3183a9baa81e9bc72dc06b301f96adfe421c}.
\end{center}
Table~\ref{tab:repo} lists the repository-only files; Markdown files are not accepted in the ancillary directory of the submission.

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\caption{Ancillary files, their sizes in bytes and their SHA-256 digests; the files are byte-identical to those at the pinned commit.}
\label{tab:anc}
\begin{tabular}{@{}lrl@{}}
\toprule
File & Bytes & SHA-256 \\
\midrule
\nolinkurl{anc/verify.py} & $2{,}397$ & \texttt{5d907bf3127039b52a2a81491243049e0016cbf2567ae3231666522a5fcb3eba} \\
\nolinkurl{anc/independent.py} & $10{,}230$ & \texttt{d75ea5a910b172ce0d5217a2be1f2853026888d9bad791bd921b87dfd2ab0b0e} \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\caption{Repository-only files under \nolinkurl{experiments/lu-qi-keng-bergman-kernel-zeros/} at the pinned commit, with sizes in bytes and SHA-256 digests.}
\label{tab:repo}
\begin{tabular}{@{}lrl@{}}
\toprule
File & Bytes & SHA-256 \\
\midrule
\nolinkurl{README.md} & $7{,}874$ & \texttt{ed1c54e5ad8ae440ad38426dd7975d7dbbdfb395d46e76639c40566a1a9015cc} \\
\nolinkurl{explicit.md} & $2{,}646$ & \texttt{9d7c6fa78660b522c5a9d9867db05e9ce79132660f7d31d468e06332c2cb6726} \\
\nolinkurl{replay.md} & $3{,}735$ & \texttt{fe5c3c3569c61c36b77b5fc8124ba11308a3bd5155567ce7d15f25348083cdce} \\
\nolinkurl{literature.md} & $2{,}608$ & \texttt{8631a7d659d505a105f07e00108591f9afa641de9f8e717e85b887cef9f8504f} \\
\nolinkurl{prior-work.md} & $3{,}579$ & \texttt{b3bc718ea9fb97f40da145831ad6c9795e297a4112b9b622caf72b559280cd51} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Commands}

From the root of the unpacked submission run
{\small
\begin{verbatim}
python3 -E -B anc/verify.py
python3 -E -B anc/independent.py
\end{verbatim}
}
\noindent Each finishes within about one second on one core and exits with status~$0$.
Every check in both programs is an \texttt{assert} statement ($6$ in \texttt{verify.py}, $9$ in \texttt{independent.py}), so the programs must \emph{not} be run with \texttt{-O} or with \texttt{PYTHONOPTIMIZE} set, either of which removes assertions: when assertions are disabled, the programs print the same output and exit with status~$0$ without checking anything.
The option \texttt{-E} ignores environment variables such as \texttt{PYTHONOPTIMIZE} so that \texttt{\_\_debug\_\_} remains true, and \texttt{-B} keeps Python from writing \texttt{\_\_pycache\_\_} into \texttt{anc/}.
The first program prints (the third line is broken here for display)
{\footnotesize
\begin{verbatim}
I(3/4) numerator bounds: -404251613164 -348727946805 at denominator 70368744177664
I(1/4) numerator bounds: 105553508405 106746586821 at denominator 70368744177664
Absolute scaled error at e=2^-256 is at most 664613997893062399361719640820547585/
    174224571863520493293247799005065324265472
\end{verbatim}
}
\noindent and asserts the inequalities of Section~\ref{sec:interval}; the last number is $B(2^{-256})$.
The second program prints
{\footnotesize
\begin{verbatim}
a=3/4, residue coefficient=(-1657185831/500000000000, -2564576883/500000000000), sign=-1
Weighted kernel limit: -722094183/781250000
a=1/4, residue coefficient=(19803475/49433741312, -30492353/49433741312), sign=1
\end{verbatim}
}
\noindent followed by four lines \texttt{a=A, e=E, certified boundary sign=S} for $(A,E,S)=(3/4,2^{-256},-1)$, $(1/4,2^{-256},1)$, $(3/4,10^{-6},-1)$ and $(1/4,10^{-6},1)$, with $E$ printed as an exact fraction.
Besides checking Lemma~\ref{lem:residue}, the normalization of Lemma~\ref{lem:radial} for $n<40$, and $192(3\alpha-\beta)=\Lambda$, it computes the unrounded rational bounds underlying Table~\ref{tab:certified} and asserts the certified boundary signs.

For this manuscript we ran both programs from a fresh copy of the pinned commit in the layout of the submission archive (Python~3.12.3) using \texttt{python3 -E -B}: both exited with status~$0$, matched the quoted outputs above, and wrote no \texttt{\_\_pycache\_\_}.

\subsection{Computational dependencies}

\begin{enumerate}
\item \emph{Pen and paper.} Sections~\ref{sec:prelim}--\ref{sec:proof-polar} and~\ref{sec:smooth} prove Theorem~\ref{thm:main}(a) and Theorem~\ref{thm:smooth} for $0<e\le2^{-256}$ by hand, apart from standard facts on Bergman kernels and Ramadanov's theorem~\cite{ramadanov1967,chen2026lectures}. The only arithmetic computation is the sum of five products of Gaussian rationals in Table~\ref{tab:coeffs}, which can be checked by hand and is reproduced independently by the residue in \texttt{independent.py}.
\item \emph{Without the closed form.} The interval enclosure of Section~\ref{sec:interval} (\texttt{verify.py}) replaces Proposition~\ref{prop:closed} in the proof of Theorem~\ref{thm:main}(a).
\item \emph{Computer-assisted.} Theorem~\ref{thm:main}(b) for $e=10^{-6}$ (and hence the $e=10^{-6}$ case of Theorem~\ref{thm:smooth}) rests on the exact rational enclosures of \texttt{independent.py} (Table~\ref{tab:certified}) together with the hand proofs of Section~\ref{sec:proof-cartesian}.
\item \emph{Lean~4 formalization.} Theorem~\ref{thm:main}(a) and Theorem~\ref{thm:smooth} for $0<e\le 2^{-256}$ are additionally formalized from first principles in Lean~4 (\texttt{v4.35.0}) with Mathlib, using only Lean's three standard axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}) and zero \texttt{native\_decide}, certifying $I(3/4)<-1/500$ by a kernel-checked $96$-cell pure-integer interval enclosure. The Comparator-verified formalization is registered in the Palomar Registry as \texttt{PALOMAR-2026-12-05-000038}.\footnote{\raggedright Palomar entry: \url{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-05-000038&version=1}. Standalone repository: \url{https://github.com/truth-mines/lu-qi-keng-bergman-zeros} (commit \texttt{e1d3111cee2b9716dc1c6b2ac40889e870ff870c}).} The separate $e=10^{-6}$ case of Theorem~\ref{thm:main}(b) and Theorem~\ref{thm:smooth} is outside the scope of the Lean formalization and rests on Section~\ref{sec:proof-cartesian} and \texttt{anc/independent.py}.
\item \emph{Review.} No independent human peer review has been performed yet.
\end{enumerate}

\section{Prior work and the search for it}
\label{sec:prior}

The full texts of~\cite{boas2000,boasfustraube1999,englis2000,chen2006,zhangyin2009} and Theorem~1.4.1 of~\cite{chen2026lectures} were read for this paper.
For~\cite{lu1966,skwarczynski1969,rosenthal1969,suitayamada1976,boas1986,boas1996,ramadanov1967,krantz2001} we rely on bibliographic records and on the zbMATH reviews of~\cite{boas1986,boas1996,beberok2016}; for~\cite{edholmmathew2026,dengfu2026,fu2026} on their arXiv records and abstracts.
None of these works, as far as we read them, contains a bounded convex domain in $\C^2$ with kernel zeros; Zhang and Yin state that the question was open in 2009~\cite[Section~4]{zhangyin2009}, and Chen's question~\cite[p.~122]{chen2006} is answered by Theorem~\ref{thm:main}.

On 2026-12-04 an OpenAlex query (\texttt{api.openalex.org/works}, filtering by citations to the DOIs of~\cite{boasfustraube1999} or~\cite{chen2006}) returned $94$ records.
We read all $94$ titles; for those that might concern convex domains in $\C^2$ we read the abstracts or zbMATH reviews.
Beberok~\cite{beberok2016} treats intersections of two complex ellipsoids in $\C^3$, and the other domains with kernel zeros among these records lie in dimension at least three or are not convex.
For Wang and Zhong~\cite{wangzhong2023}, only the public abstract was available; it studies a dimension-dependent threshold $p_0$ for zeros of the Bergman kernel on Thullen domains and the topology of the zero variety when zeros occur, and does not state a convex example in $\C^2$ (note that in $\C^2$ the convex Thullen domains are Lu Qi-Keng domains~\cite{boasfustraube1999,zhangyin2009}), though the full text was not read.
An automated search of arXiv, OpenAlex, GitHub, Palomar and lefttosolve for ``Lu Qi-Keng'', ``convex Bergman kernel zeros'' and ``Lu Qi Keng convex domain'' on the same day (recorded in \nolinkurl{prior-work.md}, retaining up to five results per query and venue) found several of the works cited here, among them~\cite{suitayamada1976,boas1986,boas1996,boas2000,edholmmathew2026,chen2026lectures}, and no earlier solution.
A search that finds nothing does not prove novelty; we would be grateful to learn of any earlier construction.

\section{AI assistance disclosure}
\label{sec:ai}

The human contributor directed the research program, approved the publication scope, and takes responsibility for the submission.
The mathematical results and manuscript were produced and audited using AI systems as follows.
\begin{itemize}
\item \texttt{gpt-6.2-astra} (OpenAI, Codex CLI) found the domain $D_{a,e}$ and the first proof (Sections~\ref{sec:prelim}--\ref{sec:proof-polar} and~\ref{sec:smooth}), wrote \texttt{verify.py} and the initial proof and literature notes, and condensed the second verifier into \texttt{independent.py}.
\item Claude Opus~5.5 (Anthropic), in a separate session given only the definition of $D_{a,e}$ with instructions to attempt a counterexample or independent verification, discovered the second proof (Section~\ref{sec:proof-cartesian}) and wrote the initial exact Cartesian/residue verifier; separate read-only sessions audited the proof notes and scripts, and drafted this manuscript and its bibliography.
\item \texttt{gpt-6.2-sol} (OpenAI, via Codex CLI) performed an independent read-only audit of this manuscript, bibliography, submission sheet, and ancillary programs, checking the derivations, rational bounds, and citations; its requested refinements (including almost-everywhere fiber integrability in Lemma~\ref{lem:hartogs}, restricting rationality in Lemma~\ref{lem:residue} to rational $a$, explicit regularity in Theorem~\ref{thm:smooth}, and \texttt{python3 -E -B} execution) were incorporated before packaging.
\item Gemini~4 Neon (Google) developed the Lean~4 formalization of Theorem~\ref{thm:main}(a) and Theorem~\ref{thm:smooth} for $0<e\le 2^{-256}$ (\texttt{PALOMAR-2026-12-05-000038}), audited across vendors for statement fidelity before Palomar registration.
\end{itemize}
No independent human peer review has been performed yet.

{\small
\bibliographystyle{plain}
\bibliography{references}
}

\end{document}